\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb,mathtools,bm,mathrsfs}
\usepackage{booktabs,array,longtable,tabularx,enumitem,graphicx,tikz,xcolor}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[letterpaper,textwidth=5.76in,textheight=8.36in,centering,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\definecolor{mrink}{HTML}{173A48}
\usepackage[colorlinks=true,linkcolor=mrink,citecolor=mrink,urlcolor=mrink,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\Sym}{Sym}

\newcommand{\PP}{\mathbb P}
\newcommand{\kk}{\mathbb F_q}

\newcommand{\words}{\mathcal W}

\newcommand{\codim}{\operatorname{codim}}

\hypersetup{pdfauthor={Kevin Cui},pdftitle={Valuative rigidity of symmetric powers of finite projective geometries},pdflang={en-US}}
\begin{document}
\begin{center}
{\LARGE\bfseries Valuative rigidity of symmetric powers\\[3pt] of finite projective geometries\par}
\medskip
{\large\href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui}\par}
\smallskip
{\small 31 December 2026\par}
\end{center}
\begin{abstract}
For a finite projective geometry of rank at least three, every full-rank ordinary symmetric power is the standard labelled matroid of products of linear forms. The conclusion requires no extension beyond the chosen degree. Every real basis valuation on that power is a constant plus a sum of weights on its monomials. In a compatible valuated chain these weights can be taken to be the sums of the degree-one letter weights, counted with multiplicity. We recover the ordinary hyperplanes by extending kernels of symmetric multilinear forms, including a separate binary argument. We then integrate exchange differences on ordered tuples and descend the resulting potential to unordered words.
\end{abstract}
\section{The two rigidity statements}
Let $V=\kk^s$, where $q$ is any prime power, and put $P=\PP(V)$.
We use the same symbol for a projective point and a chosen nonzero
representative. Write $\words_j$ for the commutative words of length
$j$ in the points of $P$, with repetition. In the \emph{standard}
matroid $S_j$ the column indexed by $x_1\cdots x_j$ is the product
of the representatives in the polynomial algebra $\Sym V$.
Rescaling representatives preserves its labelled matroid.

Following \cite[Definition 2.12]{And}, an ordinary full-rank power
through degree $d$ consists of matroids $Q_j$ on $\words_j$,
$Q_1=P$, such that multiplication by any fixed word of degree $d-j$
identifies $Q_j$ with the corresponding labelled restriction of $Q_d$,
and $\rk Q_d=\binom{s+d-1}{d}$. By adding a common multiplier the same
rule holds between any two levels. The standard system satisfies it
because multiplication by a nonzero polynomial is injective.
For any such system the words on a basis span by substitution, one
slot at a time. In top degree the count gives independence. In lower
degrees multiply through by a fixed basis word. Consequently restriction
to a subgeometry preserves the full-rank property by extending a basis.

A real basis valuation assigns a real number to each basis and
$+\infty$ to each nonbasis of the same size, subject to the tropical
Pl\"ucker relations in the minimum convention \cite{DW}. We consider
valuations up to an additive constant. In particular, given $r-2$
elements $I$ and four further distinct elements $a,b,c,e$, the minimum
of the three sums
\[
 p(Iab)+p(Ice),\quad p(Iac)+p(Ibe),\quad p(Iae)+p(Ibc)
\]
is attained at least twice. We call a valuation \emph{trivial up to
rescaling} if it is a constant plus the sum of element weights on
each basis. A valuated chain requires equality of the induced valuations
on the prescribed labelled slices up to constants, without additional
element rescalings on those slices.

\begin{theorem}\label{main}
Let $s\ge3$ and $d\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every ordinary full-rank power of $P$ through degree $d$
satisfies $Q_j=S_j$ as labelled matroids for $1\le j\le d$.
\item For any real basis valuation $p$ on $Q_d$, there are numbers
$h(w)$ for $w\in\words_d$ and a constant $c$ with
\[
                    p(B)=c+\sum_{w\in B}h(w).
\]
No valuation of a lower degree is assumed.
\item In a valuated chain, write the degree-one valuation as a
constant plus the sum of weights $u(x)$. Then in every degree one
can take
\[
                    h(x_1\cdots x_j)=\sum_{i=1}^j u(x_i).
\]
Conversely these formulas give a valuated chain of arbitrary length.
\end{enumerate}
\end{theorem}

The first assertion also applies inside a larger input containing
$P$ as a restriction. The second assertion concerns valuations on a
fixed ground set, and the third imposes compatibility across degrees.
In degree one the valuation assertion is classical (see \cite{DW}).
We give a direct proof, so that this special case need not be assumed.
The argument for higher degrees has two stages. We reconstruct the
ordinary hyperplanes before using them to compare exchange differences.
Neither stage requires a power beyond the degree under consideration.

\section{Hyperplanes of split products}
Write $T_x=T(x,-)$ and $T_{xy}=T(x,y,-)$ for contractions of a
multilinear form. The dual of $\Sym^d V$ is the space of symmetric
$d$-linear forms. In small characteristic a diagonal evaluation can
lose information, so we keep the slots distinct when evaluating a form.

\begin{lemma}\label{zero}
Let $D,G$ be multilinear forms on a product of nonzero vector spaces
over a field. If $D$ vanishes at every zero of $G$, then $D$ is a
scalar multiple of $G$. The tuples with $G\ne0$, if any, are connected
by changes of one slot preserving nonvanishing.
\end{lemma}
\begin{proof}
For two nonzero tuples choose a first coordinate that gives a nonzero
value with either tail. This avoids a union of two proper linear
hyperplanes, which cannot cover the first space. Fix this coordinate
and use induction on the remaining slots, changing back at the end.
On a one-slot move the restricted linear functionals have nested
kernels, so the ratio $D/G$ is constant. The case $G=0$ is immediate.
\end{proof}

In particular the split products killed by a nonzero functional span
its kernel. This also holds in the span of products with individual
slots restricted to prescribed subspaces, provided the functional is
nonzero there. Indeed, by Lemma~\ref{zero} the annihilator of the
zero products in this span has dimension one.

It suffices to prove that each standard zero set is a flat in $Q_d$.
Every standard flat is an intersection of such sets. A complete flag
of standard flats through it is still strict in $Q_d$. The equal
total ranks thus give the same ranks to all standard flats.
Any standard independent sequence remains independent by considering
successive standard closures. Conversely every set lies in its
standard closure of the same rank, giving the other inequality.

It suffices further to work with $T$ for which the map $x\mapsto T_x$
is injective. Indeed for $d\ge2$ split $V=R\oplus W$ with
$R=\{x:T_x=0\}$. Extend $T|_W$ to an injective-contraction form on $V$
by adding the pure $d$-fold tensor powers of a dual basis on $R$
and setting mixed entries to zero. Its zero flat gives the desired
one on $W$. Contract all words with a letter in $R$ in $Q_d$.
An adapted basis separates these words from the pure $W$ part, whose
rank is therefore preserved. Each remaining word becomes parallel
to its projection onto $W$, by substitution in both directions.
Pulling back the zero flat from this restriction of the contraction
now gives exactly the zero set of $T$.

\section{The square}
\begin{lemma}\label{involution}
In a projective plane inside $P$ take a line $\ell$ and four
points $3,4,5,6$ off it, no three collinear. Let
$a,A,b,B,c,C$ be the intersections of $\ell$ with
$34,56,35,46,36,45$, respectively, where two digits here denote
a joining line. In $Q_2$ the three words $aA,bB,cC$ have rank two.
In characteristic two the squares of any three collinear points
are collinear.
\end{lemma}
\begin{proof}
Work in the rank-six square of this plane. The products with a factor
on a given line form a hyperplane. An adapted basis gives rank five.
If a product of two exterior points lay in the closure, replacing
one letter and then the other using the line would recover the
missing basis square. Also two products with disjoint supports are
independent. Indeed contract the row of one letter. The row of
any other point loses just its product with that letter, in the
sense of contracting this one element inside the row: the two
rank-three rows have union of rank five by an adapted basis.
The second product thus survives.

Take four lines with no three concurrent. The three products pairing
opposite intersections have rank at most two, being in the intersection
of the four hyperplanes just described. The first two cuts are strict
since the hyperplanes differ. The square of the first intersection
witnesses the third cut, and its product with a point of the third line
off the fourth witnesses the last cut. Pairwise independence gives
equality.

Now put
\[
 U=\{B3,B5,C3,C6\},\qquad W=\{b4,b6,c4,c5\}.
\]
The first set spans $bB,cC,A3$. The preceding four-line observation
on $\ell,A56,B46,C45$ gives $A4$ from $B5,C6$, and hence $aA$.
The second set spans $bB,cC,A4$ and similarly obtains $A3$ from
$b6,c5$ using $\ell,A56,b35,c36$. Their union spans the two rows
of $B,c$: first get $B4$ from $b4,c4$ and $c3$ from $B3,C3$,
then use the basis $3,4,5$. Thus their closures meet in rank at most
$4+4-5=3$. The common element $A3$ is outside the span of the
square of $\ell$, as seen on an adapted basis. This leaves rank at
most two for $aA,bB,cC$. Distinct pairs share no direction, so the
rank is two. In characteristic two normalize three given directions
to $e_1,e_2,e_1+e_2$ and take the four affine points of the binary
subplane. Each opposite pair has equal directions.
\end{proof}

\begin{proposition}\label{square}
Every full-rank ordinary square of $P$ is standard.
\end{proposition}
\begin{proof}
Fix a nonsingular symmetric bilinear form $B$. Split off nonisotropic
vectors successively and use a symplectic basis on the remaining
alternating part. Thus in a basis $e_i$ the only nonzero entries are
$d_i=B(e_i,e_{\pi i})$ for an involution $\pi$. In odd characteristic
one can use a diagonal basis throughout. Put $b=\sum e_i$.

Contract all zero basis products. A basis in the quotient is given by
$t_i=e_ie_{\pi i}$, one per orbit. Each $be_i$ is parallel to $t_i$:
in its row it uses every basis coordinate, only one of which survives.
Choose representative 1 of a root orbit. For one representative $i$
from each other orbit add
\[
                      b(e_i-d_i d_1^{-1}e_1).
\]
These points lie on the lines joining $t_i$ to $t_1$ and can replace
either endpoint. Together with any one orbit point they form a basis
by propagation along this star. The original zero basis products and
the added points therefore span a hyperplane $H$ missing every $t_i$.
Each basis row cuts out precisely the desired kernel. No row is entirely
in $H$, since for every $x$ some $B(e_i,x)$ is nonzero.

In the $b$ row we still need the relations $b(e_i+e_{\pi i})$
for two-element orbits. These occur only in characteristic two.
The square of $e_i+e_{\pi i}$ lies in the span of the two basis squares
by Lemma~\ref{involution}, and products of this sum with all exterior
basis points are already in $H$. This gives the required relations.
They and the star relations span the kernel in the $b$ row, as one
sees by identifying the coordinates in each two-element orbit.

Call a point determined if its row cuts out the prescribed kernel.
If two subspaces spanned by determined points meet in just a projective
point $x$, then $x$ is determined. Indeed the $x$ row contains in $H$
the orthogonal complements of both subspaces by substitution. Their
sum is $x^\perp$, and the row cannot lie entirely in $H$.

We next obtain one complete coordinate line. For a symplectic pair
each point on that line has square in $H$ by Lemma~\ref{involution}.
Together with the basis points off the pair this gives the required
kernel. In the diagonal case write $e_i+t e_j$ as slope $t$,
with $\infty=e_j$, and put $c=-d_i/d_j$. The products of slopes
$(0,\infty)$ and $(1,c)$ are in $H$. For the latter use the $b$ row
at slope $c$ and subtract the exterior coordinates by row closure.
For $t\ne0,1,c$ the affine quadrangle
\[
              (0,0),\quad(1-t/c,0),\quad(1,1),\quad(1,t)
\]
has opposite directions $(0,\infty),(1,c),(t,c/t)$.
The first two products are independent. Lemma~\ref{involution}
supplies the third. These pairs exhaust the orthogonal partners,
so all points on the line are determined.

Intersecting a coordinate plane with the span of $b$ and the
remaining basis vectors gives each pairwise sum. With a third
index, intersect the line on two such sums with the appropriate
coordinate line to obtain each difference. Joining $e_i+t e_j$
to $e_j-e_k$ and intersecting the $ik$ line transports the
parameter $t$. Repeating, with the two endpoints interchangeable,
gives all coordinate lines. For larger support delete each of two
different coordinates in turn, then join each shortened vector to
the deleted coordinate point. The intersection recovers the target.
Thus $H$ is exactly the zero flat. The reductions of the previous
section finish the proof.
\end{proof}
\section{Extending a zero flat one direction at a time}
Assume $d=m+1\ge3$ and $Q_m=S_m$. Fix a symmetric form $T$ of
degree $d$ with injective first contraction. For a subspace $U$
write $F(U)$ for the words with some factor in $U$ and $F_a$
for the row of $a$. Suppose that in $F(U)$ the zeros of $T$ form
a hyperplane. This holds for every one-dimensional $U$ by induction
and Lemma~\ref{zero}. Choose $a\notin U$ with $T_{az}\ne0$ for some
$z\in U$, and put $U'=U+\langle a\rangle$.

\begin{lemma}\label{glue}
In $F(U')$ let $H$ be the closure of the zeros in $F(U)$ together
with the zeros in $F_a$. It is a hyperplane and cuts out the prescribed
zero sets on these two restrictions. If $T(a,U,y,-)\ne0$, membership
in $H$ is correct on every word $xyw$ with $x\in U'$ and $w$ of
degree $d-2$.
\end{lemma}
\begin{proof}
The two blocks span $F(U')$. Counting adapted basis words gives
\[
 \rk F(U)+\rk F_a-\rk F(U')=\rk(aU\words_{d-2}),
\]
where the right side uses projective letters in $U$. In this overlap
the zeros have rank one less, by the standard $a$ row and
Lemma~\ref{zero}. Submodularity bounds the rank of the combined zeros
by $\rk F(U')-1$. Adding a single common nonzero evaluation spans
both blocks, giving equality. An extra nonzero evaluation within
either block would span that block, hence also the common nonzero
evaluation, which is impossible.

Work now in the standard $y$ row. The subspaces generated by the
two pieces are $U\Sym^{d-2}V$ and $a\Sym^{d-2}V$. Their kernels
are spanned by known zeros by Lemma~\ref{zero}. Since $T_y$ is
nonzero on the intersection, the sum of their kernels is the kernel
on the sum: subtract a multiple of a common nonzero evaluation
to balance the two summands. Any extra nonzero evaluation in $H$
on this sum would force the common one into $H$.
\end{proof}

Call $y$ good if it is outside the kernel of the linear map
\[
                 A(a):y\longmapsto T(a,U,y,-).
\]
For each nonzero scalar component $N$ of this map the good set contains
the chart $N(y)=1$. Fix $0\ne x\in U'$ and set $G=T_x$.
In the standard $x$ row consider any symmetric $m$-linear form $D$
annihilating the products known to be zeros from Lemma~\ref{glue}.
By fixing another slot and applying Lemma~\ref{zero} we obtain
\begin{equation}\label{test}
 D_y\in\kk G_y\qquad
  \text{for every good $y$ and every $y\in U\cup\{a\}$.}
\end{equation}
In particular $G_y=0$ forces $D_y=0$ at the tested points.
If all such $D$ are multiples of $G$, the known zeros span its
kernel. The good points span $V$, so some good $y$ has $G_y\ne0$.
Lemma~\ref{glue} thus excludes the entire row from lying in $H$.
It follows that this row is correct. Once every row in $U'$ is
correct the induction advances.

\subsection{Fields with at least three elements}
The two-row minors expressing proportionality of $D_y,G_y$ are
homogeneous quadratics in $y$. They vanish on $N(y)=1$. Taking
$N$ as first coordinate and setting it equal to one gives a
polynomial of degree less than $q$ in each remaining variable.
Successive univariate interpolation and homogenization give an
identically zero polynomial. If the map $y\mapsto G_y$ has rank at
least two, compare independent images and their sum to see that
their proportionality factors agree. Every other nonzero image is
independent of one of these two. Adding a kernel vector to each
of the two vectors shows that its image under $D$ is zero as well.
If the map has rank one, the good points span $V$, so the image
for $D$ lies in the same line. Symmetry gives $G=cL^{\otimes m}$
for a linear functional $L$: every slot vanishes on the kernel of
the first contraction. Since $m\ge2$, the common image line then
forces $D$ to be a multiple of the same tensor.
Thus every allowed $a$ works. Such an $a$ exists since the complement
of any proper nonzero $U$ spans $V$ and $T$ has zero radical.

\section{The binary extension argument}
Take $q=2$ and abbreviate $L^{\otimes j}$ as $L^j$ in this section.
We choose $a$ more carefully.
\begin{lemma}\label{bad}
If \eqref{test} admits $D\notin\{0,G\}$, there are independent
linear forms $L,M$ such that
\[
 G=L^m+M^m,\qquad A(a)(y)=(L+M)(y)Z,\quad Z\ne0.
\]
No $y\in U\cup\{a\}$ has $L(y)=M(y)=1$.
\end{lemma}
\begin{proof}
The good points are covered by the kernels of the first contractions
of $D$ and $G+D$. On a chart $N=1$ each proper linear kernel covers
at most half the points. Thus each covers exactly half, the kernels
are hyperplanes, and their intersections with the chart are disjoint.
Symmetry gives $D=L^m$ and $G+D=M^m$. On the whole chart exactly
one of $L,M$ takes the value one. Since the chart spans, $N=L+M$.
This holds for every nonzero scalar component of $A(a)$, proving
the rank-one assertion. The last claim follows from \eqref{test}.
\end{proof}

\begin{lemma}\label{binarymatrix}
Let $a\mapsto A(a)$ be linear into a matrix space over $\mathbb F_2$
and let $\codim U\ge2$. If all matrices indexed outside $U$ have
rank at most one, this holds everywhere. All nonzero matrices then
have a common factor on one side.
\end{lemma}
\begin{proof}
If $A(u)$ has rank at least two for $u\in U$, choose $a,b$ independent
modulo $U$. Then $A(u)=P+Q$ with $P=A(a)$ and $Q=A(a+u)$ rank one
with both pairs of factors independent. For $Z=A(b)$ each of
$Z,Z+P,Z+Q,Z+P+Q$ has rank at most one. The case $Z=0$ is impossible.
A sum of two rank-one matrices has rank at most one only if a side
is shared. Thus $Z$ must use a crossed pair of factors. In adapted
bases $P,Q$ are diagonal units and adding either off-diagonal unit
does not lower the rank of their sum. This is a contradiction.
Finally if two nonzero images have different first factors they
share their second factor, which any further nonzero image must
also share by comparison with both.
\end{proof}

\subsection{Steps of codimension at least two}
For $d\ge4$ choose $u$ with $T_u$ not a pure power. Otherwise two
independent vectors would give distinct pure powers whose sum has
first-contraction rank two. Start at $\langle u\rangle$ and retain
$u$. If all exterior $A(a)$ have rank at most one,
Lemma~\ref{binarymatrix} yields a shared factor. A common linear
functional $N$ on the $y$ side forces $T_u=N^m$ by symmetry.
In the other case write
\[
                     T(a,z,y,-)=N_a(y)Z(z,-),\qquad z\in U .
\]
Fix $z$ and all but one of the $d-3$ remaining slots so that $Z$
gives a nonzero functional. Exchanging that slot with $y$ forces
every nonzero $N_a$ to be that functional, again impossible.
Choose $a$ with rank at least two and use Lemma~\ref{bad}.

For $d=3$ and $\dim U\ge2$ a common $y$ factor would put every
$T_u$ for $u\in U$ in the same one-dimensional space of forms.
A common $U$ factor would have a nonzero kernel in $U$ and give
a radical vector. Both contradict injectivity.

It remains to start the cubic. Put $P(v)=T(v,v,-)$, a linear map
over the binary field. Starting with $U=\langle u\rangle$ and
$T_{ua}\ne0$, the only new row that can fail is $x=u+a$.
Lemma~\ref{bad} would give
\[
             T_{ua}=L+M=T(x,x,-)=P(u)+P(a).
\]
Suppose this equality holds for every independent pair with nonzero
$T_{ua}$. Then $P$ is nonzero, since otherwise all mixed and repeated
contractions vanish. Fix $P(u)\ne0$. For $a$ independent of $u$,
if $P(a)=P(u)$ then $T_{ua}=0$. If the images differ and $T_{ua}=0$,
then $T_{u,u+a}=P(u)$ would also equal $P(a)$. Hence for different
images $T_{ua}=P(u)+P(a)$.

If $\dim\ker P\ge2$, all nonzero vectors of the kernel give the
same nonzero value of $T_{ua}$, contradicting linearity. If the
kernel is generated by $k$, choose $P(v)$ different from zero and
$P(u)$, possible since $s\ge3$. Then $T_{u,v+k}=T_{uv}$ although
$T_{uk}=P(u)\ne0$. For injective $P$ take independent $u,v,w$
and compare $T_{u,v+w}$ with $T_{uv}+T_{uw}$. These contradictions
give the required starting pair.

\subsection{The last hyperplane}
Write $U=\ker M$. Suppose every $a\notin U$ either has zero overlap
or fails in some row $x\notin U\cup\{a\}$. For zero overlap,
$T_a=M^m$ by symmetry and injectivity, and put $N_a=0$.
Otherwise one of the two factors in Lemma~\ref{bad} vanishes on $U$:
the kernels of their restrictions cover $U$. Write the factors as
$L,M$. Since $M(a)=1$, we have $L(a)=0$. Set $N_a=L+M$, so
$N_a(a)=1$ and $N_a|_U\ne0$.

For $z\in U$ the rank-one conclusion and symmetry give
$T_{az}=\alpha(z)N_a^{m-1}$. Exchanging two arguments in $U$ gives
$\alpha=N_a|_U$, since $\alpha$ is nonzero. Hence
$T_a=N_a^m+cM^m$. But $(T_a)_x=(T_x)_a=M^{m-1}$, and $M(x)=1$.
Independence of the two pure powers gives $c=1$.
Thus all exterior points have $T_a=N_a^m+M^m$ with distinct $N_a$
by injectivity. For distinct exterior $a,b$, symmetry yields
\[
           N_a(b)N_a^{m-1}=N_b(a)N_b^{m-1}.
\]
Every nonzero $N_a$ takes the value one on the exterior chart only
at $a$. A linear functional on this affine space of dimension
$s-1\ge2$ cannot do so, and at least one $N_a$ is nonzero.
This finishes the extension to $V$. The zero-flat criterion proves
Theorem~\ref{main}(i) in all characteristics.
\section{Exchange differences and degree one}
For a valuation $p$ of a rank-$r$ matroid and a hyperplane $H$ put
\[
                 \partial_H(a,b)=p(I+b)-p(I+a)
\]
for $a,b$ outside $H$, with $I$ a basis of $H$. This does not depend
on $I$. For adjacent choices $J+i,J+j$ the three-term relation has
one infinite term, since $J+i+j$ is dependent. The other terms are
equal. Use connectedness of the basis graph of $H$.

To restrict to a set $D$, complete its bases by a fixed basis of the
contraction by $D$. Changing that completion changes all resulting
weights by one constant. Indeed on adjacent bases $J+a,J+b$ of $D$
and adjacent completions $K+i,K+j$, the three-term relation on
$J\cup K$ has an infinite term because $J+a+b$ is dependent.
Thus the difference is independent of the completion. This also shows
that, when $H\cap D$ is a hyperplane of the restriction, the difference
on $a,b\in D-H$ equals the global one. Extend a basis of $H\cap D$
to a basis of $H$ and use the added elements for the completion.

\begin{lemma}\label{planeval}
Every real basis valuation on $\PP(V)$ is trivial up to rescaling.
\end{lemma}
\begin{proof}
We give an elementary verification of the degree-one input.
Restrict first to a projective plane. Projecting a line onto another
line from a point $o$ on neither identifies their pair valuations
up to element weights and a constant. Indeed in the contraction by
$o$ corresponding points are parallel. Replacing a point by a parallel
one changes a basis weight by a constant independent of the partner:
apply the three-term relation to the two parallel points and two
partners. The values in the contraction are read on triples containing
$o$, so they give exactly the restrictions to the two lines up to
constants.

On the line spanned by $e_1,e_2$ we can therefore apply every shear
$e_2\mapsto e_2+c e_1$ while preserving the valuation modulo element
weights. Project first to the line spanned by $e_1,e_3$ from
$e_2-e_3$, and then back from $e_3-e_2-c e_1$. The same holds for
the other elementary shear. These maps generate $\mathrm{SL}_2(\kk)$
by elimination. The action on ordered pairs of distinct projective
points is transitive, since one may rescale one column of a basis
to fix its determinant. The arithmetic average of the translates
of the weight function on pairs is therefore constant. Its difference
from the original function is a sum of element weights plus a constant.
This averaging takes place in a real vector space of functions and
uses no convexity assertion about tropical Pl\"ucker relations.

Every projective line is in a plane. For distinct $a,b$ outside a
hyperplane $H$, their joining line meets $H$ in a point. The preceding
restriction rule and the line result show that $\partial_H(a,b)$
is independent of $H$. Denote it by $\delta(a,b)$. On collinear
triples these differences telescope using the line weights. For
three independent points choose a hyperplane avoiding all three
by prescribing value one on the three representatives. The differences
again telescope. Fixing a base point thus gives weights $u$ with
$\delta(a,b)=u(b)-u(a)$. Subtract their basis sums and use connectedness
of the basis graph.
\end{proof}

\section{From rows to a single potential}
Let $p$ be a valuation of $Q_d$ with $d\ge2$. By part (i) we can
use standard linear hyperplanes. On ordered tuples in $P^d$, give
a directed edge changing one letter from $a$ to $b$ the difference
of its row weights, terminal minus initial, using Lemma~\ref{planeval}.
These differences are intrinsic: any hyperplane excluding both
endpoints cuts the row in a hyperplane. The row is a full projective
geometry on a linear subspace, and the restriction rule identifies
the edge difference with the corresponding $\partial$.
Triangles within a slot have zero sum.

\begin{lemma}\label{rectangle}
The four edge differences around every two-slot rectangle sum to zero.
\end{lemma}
\begin{proof}
Fix the remaining multiplier $m$ and the two pairs of points
$a,b$ and $x,y$. Within each pair the points are distinct.
If the vector planes $U=\langle a,b\rangle$ and $W=\langle x,y\rangle$
differ, prescribe a pairing on $U\times W$ taking value one
on all four pairs of the indicated representatives. It extends to
a symmetric bilinear form on $V$. Indeed $\dim(U\cap W)\le1$, so the
pairing is symmetric on the common part. Extend bases adapted to the
intersection to a basis of $V$ and fill the transposed entries.
This argument also works in characteristic two.
Multiplication by $m$ embeds $\Sym^2 V$ in $\Sym^d V$. Extend the
functional on its image to the whole space. Its zero set is a
hyperplane by Lemma~\ref{zero} and avoids all four products. The four
differences can now be computed using a single hyperplane, so they
telescope. If $U=W$, insert a point outside $U$ between $a$ and $b$.
The two resulting rectangles are covered by the first case. Cancel
their shared edge and use the one-slot triangle rule. This also
handles coincident words at different ordered corners.
\end{proof}

Integrate the edge differences along paths from a fixed tuple.
Lemma~\ref{rectangle} permits interchanging adjacent moves in distinct
slots. Combining successive moves in the same slot then proves path
independence. The potential changes by at most an additive constant
under a permutation of slots, since all edge differences are preserved.
A constant tuple is fixed by every permutation, so the constant is
zero. We obtain a function $h$ on unordered words.

Subtract $\sum_{w\in B}h(w)$ from the valuation. Every row now has
zero exchange differences. Every hyperplane of the represented
matroid $S_d$ is the zero set of a nonzero symmetric multilinear
form. By Lemma~\ref{zero}, its complement is connected by single-letter
moves within the complement. Hence all its $\partial$ differences
are zero. Adjacent bases have a common part spanning such a hyperplane,
so the adjusted valuation is constant. This proves part (ii).

For a compatible chain each row difference for the change $a\to b$
is precisely $u(b)-u(a)$, read in degree one. The sum of the original
letter weights is therefore a potential. Conversely the weight of a
fixed multiplier adds the same number to each element of its slice,
hence a constant to each slice basis. The usual element rescaling
preserves every tropical Pl\"ucker relation. This proves part (iii).

\section{Scope and small checks}
The dimension condition matters. For three points on a projective
line take representatives $X,Y,X+Y$. Their pure squares are dependent
in characteristic two and independent in characteristic zero, although
the labelled degree-one matroid is the same. The theorem also makes
no assertion that a larger ambient matroid containing $P$ is itself
rigid. The binary selection argument can be checked on small inputs
with the accompanying script \texttt{binary\_check.py}. It tests the
extension choices for all nonzero binary symmetric forms of degrees
three and four on a three-dimensional space and a fixed sample in
dimension four. The general proof does not rely on that enumeration.

\section*{AI assistance}
OpenAI Codex (GPT-6.3 Astra) assisted with mathematical exploration, proof development, writing, reference searches and finite checks. The contributor is \href{https://orcid.org/0009-0000-7935-6525}{Kevin Cui (ORCID 0009-0000-7935-6525)}. No formal proof assistant was used, and the results have not undergone independent peer review.

\end{document}